\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={},
pdftitle={Entropy Power, Sharp Contraction and Extremal Profiles on Compact Groups}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\TV}{TV}
\begin{document}
\title[Entropy power and extremal profiles]{Entropy Power, Sharp Contraction and Extremal Profiles on Compact Groups}
\date{Preprint, December 2026}
\begin{abstract}
Let \(D(f)\) denote relative entropy with respect to Haar
probability and put \(\delta(f)=1-e^{-2D(f)}\).
On every compact connected group we prove
\(\delta(f*f)\le\delta(f)^2\) by rearrangement on the circle
and a binary sign experiment. We determine the optimal order of
the mixing time jointly in the entropy budget and the accuracy.
For \(D(g)=b\) we obtain \(D(f*g)\le(1-(3/10)e^{-2b})D(f)\),
with optimal dependence on \(b\) up to an absolute factor.
We also identify the leading character contribution to long
ordered products. On compact groups with a nontrivial character
and no quotient of order two or three, we compute the first
two corrections to the leading term \(ab\) of the maximal output
divergence at small input divergences \(a,b\). At \(a=b\), a
quotient of order five raises the profile above that of the
circle by \(a^{7/2}/30+O(a^4)\). Near maximizers at this precision
approach exponential tilts of a common character of order five.
For densities bounded by two, submultiplicativity
of \(\delta\) holds exactly on the compact groups without a
quotient of order two.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}

\section{Entropy power and mixing}

Let \(G\) be a compact connected Hausdorff group with Haar probability
\(m_G\). We allow noncommutative groups. For a probability density \(f\)
write
\[
 D(f)=\int f\log f,\qquad h(f)=-D(f),\qquad
 \delta(f)=1-e^{-2D(f)},\qquad
 \beta(f)=\tfrac12\int |f-1|.
\]
Here and throughout, integrals on a group use Haar probability,
logarithms are natural, \(0\log0=0\), and input divergences are
finite. Thus \(\beta(f)\) is the total variation distance to Haar
probability. Products of independent increments in their prescribed
order have density
\(f_1*\cdots*f_n\), where \(f*g(x)=\int f(y)g(y^{-1}x)\,dm_G(y)\).

The entropy power \(N(f)=e^{2h(f)}\) is at most one, with equality
at the Haar density. A lower bound \(N(f*f)\ge 2N(f)\) therefore
cannot hold throughout the range. Subtracting \(N(f)^2\) from
the right side gives a bound that is exact at Haar and has the
Gaussian doubling factor in the limit of high concentration.

\begin{theorem}\label{main}
On every compact connected group,
\[
 \boxed{\,N(f*f)\ge 2N(f)-N(f)^2\,}
 \qquad\text{or equivalently}\qquad
 \delta(f*f)\le\delta(f)^2.
\]
In particular,
\[
 h(f*f)-h(f)\ge\tfrac12\log(2-e^{-2D(f)})
                     \ge\tfrac{\log2}{2}\,\beta(f)^2 .
\]
The coefficient of squared variation is best possible uniformly
over the groups.
\end{theorem}

Doubling the number of factors reduces \(1-N(f)\) to at most
its square. This gives a uniform estimate for the first
time a convolution power approaches Haar probability.

\begin{theorem}\label{time}
For \(C>0,\ 0<\epsilon\le1/4\), the supremum over compact connected
groups \(G\) and densities with \(D(f)\le C\)
of the first positive integer \(n\) with \(\beta(f^{*n})\le\epsilon\)
is comparable, with absolute constants, to
\[
           1+\frac{\log(1/\epsilon)}{-\log(1-e^{-2C})}.
\]
The order is unchanged if only dyadic \(n\) are permitted. The circle
already gives the lower bound. At \(C=0\) the first time is one.
\end{theorem}

On compact connected abelian groups Christ and Iliopoulou \cite[Theorem 1]{CI}
establish a Riesz--Sobolev comparison with the circle. Satomi
\cite[Theorem 1.2]{Satomi} gives a real-line comparison under a support condition
on unimodular groups. We include a direct proof of the circle comparison
with no support restriction, valid for every ordered product on every
compact connected group. We then prove the entropy estimate on the
circle by conditioning on the product of two binary signs.
The argument uses both the sum and the difference, which have the same
law after rearrangement.

Harremo\"es \cite[Sections 5--6]{Har} studies entropy convergence of
convolution powers. Gavalakis, Kontoyiannis, Sriramu and Wagner
\cite[Sections 1 and 3]{GKSW} prove entropy stability estimates
and exponential convergence for walks on connected compact
metrizable abelian groups. Theorem~\ref{time} gives a time of
order \(e^{2C}\log(1/\epsilon)\) for \(C\ge1\), already necessary
on the circle. For long products of different increments,
Theorem~\ref{hetero} shows that only a single conjugate pair of
characters can contribute at the maximal rate, even when the
group is nonabelian.

There are two distinct extensions from equal to unequal inputs.
Theorem~\ref{contract} in Section~\ref{contraction} gives the
optimal order of the contraction
for one arbitrary input with the entropy of the other fixed.
Theorem~\ref{profile} identifies the first two corrections to
the product of the two small divergences when the leading
coefficient is one. Here we can drop connectedness. A quotient
of order five forces the character of a near maximizer to have
order five (Corollary~\ref{fifth}). Quotients of order two or
three obstruct the local inequality for \(\tanh D\) in
Corollary~\ref{local}.
For \(\delta\) and densities bounded by two, Theorem~\ref{cap}
shows that only a quotient of order two obstructs the inequality.

\subsection*{Measure conventions}
All the arguments with densities reduce to metrizable groups.
Indeed, approximate a countable list of integrable functions in
\(L^1\) by a sequence of continuous functions for each. For one
such continuous function \(u\) put
\[
 d_u(x,y)=\max_{s,t\in G}|u(sxt)-u(syt)|.
\]
This continuous bi-invariant pseudometric vanishes precisely on
pairs in the same coset of a closed normal subgroup. The quotient
is metrizable, since it is compact with a separating continuous
metric. Intersect the kernels for the countable family. The
resulting quotient embeds in a countable product of compact metric
groups. Haar probability pushes forward to Haar probability, so
pullback is an \(L^1\) isometry with closed range and carries
convolution to convolution. Thus all the original functions factor
through this quotient up to null sets. One may include any specified
characters or \(L^2\) test functions in the list. A character with
a nonzero coefficient of a factored function is trivial on the
kernel by translation invariance. Connectedness and the absence of
a specified finite quotient pass to quotients.

\section{Rearrangement on a compact connected group}

For a nonnegative integrable function \(f\) write \(f^\#\) for the
equimeasurable symmetric decreasing function on \(\T=\R/\Z\).
Write \(f\prec g\) when the integrals agree and every integral of
\((f-t)_+\) is bounded by the corresponding one for \(g\).

\begin{prop}\label{arr}
For nonnegative integrable functions in any order,
\[
                  f_1*\cdots*f_n\prec f_1^\#*\cdots*f_n^\#.
\]
In particular every convex integral of the product is at most that of
the circle product whenever defined.
\end{prop}
\begin{proof}
For measurable \(A,B\) with masses \(a,b\), fix \(0\le t\le\min(a,b)\)
and put \(J(A)=\int\min(\ind_A*\ind_B,t)\). We show
\begin{equation}\label{trunc}
                  J(A)\ge t\min(1,a+b-t).
\end{equation}
The functional is left-translation invariant. For a left translate
\(A'\) the two convolutions from union and intersection bracket the
original two pointwise and have the same sum. Concavity gives
\(J(A\cup A')+J(A\cap A')\le2J(A)\).
For \(a\le t\) the value is \(ab\), and for \(a\ge1-b+t\) it is
\(t\) by pointwise overlap. In the intervening interval put
\[
                 s=\min(a-t,1-b+t-a,a(1-a)).
\]
Some left translate has \(|A\cap A'|=a-s\), since overlap varies
continuously by \(L^1\) translation continuity, starts at \(a\), has
average \(a^2\), and \(G\) is connected. Replace \(A\) with equal
probabilities by its union or intersection with this translate.
Iterate, holding endpoints fixed. Choices are needed at only countably
many nodes. The masses form a bounded martingale with increments
\(\pm s\), hence converge almost surely, and \(s\to0\) forces the
limit to be an endpoint. As the mass tends to \(t\), use
\(ab-(a-t)_+\le J\le ab\). At the other endpoint use
\(\min(t,(a+b-1)_+)\le J\le t\). By bounded convergence and the fixed
mean, the expected limiting value is the affine chord
\(t(a+b-t)\). Expected \(J\) never increases. This proves
\eqref{trunc}, with degenerate cases immediate.

For centered arcs the convolution at circle distance \(x\le1/2\) is
\(\max(0,a+b-1,\min(a,b,(a+b)/2-x))\) by interval overlap.
Its superlevel set at height \(0<s<\min(a,b)\) has length
\(\min(1,a+b-2s)\) when \(s\ge a+b-1\), and length one below
that range. Thus if \(t\le a+b-1\) the truncated integral is
\(t\). Otherwise integrating these lengths from zero to \(t\)
gives \(t(a+b-t)\). Above the smaller mass the positive part
vanishes. For a third set \(C\), use
\[
 \int_C\ind_A*\ind_B
 \le \inf_{t\ge0}\left\{t|C|+\int(\ind_A*\ind_B-t)_+\right\}
 \le \int_{C^\#}\ind_{A^\#}*\ind_{B^\#},
\]
where the last infimum on the circle is attained at the boundary
height of the centered arc. Integrate the set comparison over both
input heights. Taking \(C\) to be an output superlevel proves
majorization for two factors.

Circle convolution preserves symmetric decrease by the arc formula.
Testing an additional convolution against a centered arc amounts to
testing the previous rearranged output against the convolution of that
arc with the next rearranged input. This is again symmetric decreasing.
Layer cake and majorization allow substitution of the previous circle
product. Induction proves the assertion. The convex conclusion follows
by positive-part representation, with approximation at the endpoints.
\end{proof}

\section{A binary entropy comparison}

Let
\[
 d(r)=\tfrac12[(1+r)\log(1+r)+(1-r)\log(1-r)],
 \quad \kappa(s)=d((d^{-1}(s))^2),
\]
using the inverse on \([0,1]\). If \(T,T'\) are independent copies
in \([-1,1]\) and \(J=\E d(T)\), then
\begin{equation}\label{binary}
                     \E d(TT')\le\kappa(J).
\end{equation}
Indeed \(s\mapsto d(c d^{-1}(s))\) is concave for \(0\le c\le1\).
Its derivative at \(s=d(r)\) is
\(c\operatorname{arctanh}(cr)/\operatorname{arctanh}(r)\).
Monotonic decrease follows from
\[
 \operatorname{arctanh}(cr)\ge
 \frac{c(1-r^2)}{1-c^2r^2}\operatorname{arctanh}(r).
\]
Use \(\operatorname{arctanh}(r)=r\int_0^1(1-r^2u^2)^{-1}du\)
and compare integrands by cross multiplication. Jensen, first at
fixed \(T\) and then in \(T\), proves \eqref{binary}.

\begin{lemma}\label{bell}
Put \(F(x)=x-\frac12\log(2-e^{-2x})\). For \(A\ge0\) and
\(0\le J\le\log2\),
\[
         F(A+J)\ge\min\{F(A)+\kappa(J),\, A+\kappa(J)/2\}.
\]
\end{lemma}
\begin{proof}
We first establish for \(0\le q,r\le1\)
\begin{equation}\label{scalars}
 1-e^{-d(q)}\le q^2/2,\qquad
             2d(r)-d(r^2)\ge\log(1+r^2).
\end{equation}
For the first, \(R(q)=-\log(1-q^2/2)-d(q)\) vanishes at both
endpoints, \(R'(0)=0\), and
\[
 R''(q)=q^2(2-3q^2)/[(1-q^2)(2-q^2)^2].
\]
The derivative first increases and then decreases to minus infinity,
so \(R\ge0\). For the second, the difference vanishes at both
endpoints and has derivative \(2G(r)\), where
\begin{align*}
 G(r)&=\operatorname{arctanh}r-r\operatorname{arctanh}(r^2)-r/(1+r^2),\\
 G'(r)&=2r^2/(1+r^2)^2-\operatorname{arctanh}(r^2),\\
 G''(r)&=2r(r^4-6r^2+1)/[(1-r^2)(1+r^2)^3].
\end{align*}
The last numerator changes sign once in the open interval.
Thus \(G'\) first increases from zero and then decreases to minus
infinity. Since \(G(0)=0\) and \(G(1-)=(\log2-1)/2<0\), \(G\) has
one interior zero. This proves the second inequality.

Write \(r=d^{-1}(J), K=d(r^2)\). First take \(0<J<\log 2\).
The two branches cross at
\(A_*\) with \(e^{-2A_*}=2-e^K\). To the left the smaller branch
is \(A+K/2\), and the gap decreases since \(F'<1\). To the right
the gap increases by convexity of \(F\). At the crossing we need
\(2J-K\ge\log(2-(2-e^K)e^{-2J})\). Exponentiating and collecting
terms gives
\[
             (e^{2J}-e^K)^2\ge 2e^K(e^K-1),
\]
Since \(K\le J\), this is equivalent to
\(2J-K\ge\log(1+\sqrt{2(1-e^{-K})})\).
The first inequality of \eqref{scalars} at \(q=r^2\) bounds
the square root by \(r^2\), and the second proves the claim.
Endpoint cases follow by continuity.
\end{proof}

\section{The sign experiment on the circle}

Let \(p\) be an even bounded density on \(\T\). With
\(\tau p(x)=p(x+1/2)\), set
\[
 m=(p+\tau p)/2,\quad \alpha=(p-\tau p)/2,\quad
 t=\alpha/m,\quad b=m*m,\quad c=\alpha*\alpha,\quad v=c/b ,
\]
using zero on null denominators. Half-periodicity and antiperiodicity
give \(m*\alpha=0\) and \(p*p=b+c\). Pairing antipodes gives
\[
 D(p)=A+J,\quad D(p*p)=B+J_2,\qquad
 A=D(m),\ J=\int m d(t),\ B=D(b),\ J_2=\int b d(v).
\]
Draw a fair sign \(E\in\{-1,1\}\) and, given \(E\), draw \(X\)
with density \(m(x)(1+Et(x))\). These two densities are \(p\)
and \(\tau p\). Take two independent copies and set
\(C=E_1E_2,\ S=X_1+X_2,\ R=X_1-X_2\). The posterior bias of \(C\)
given both inputs is \(t(X_1)t(X_2)\). Thus
\[
 I(C;X_1,X_2)=K:=\iint m(x)m(y)d(t(x)t(y))\,dx\,dy\le\kappa(J).
\]
Conditional on \(C=e\), the joint density is
\(m(x)m(y)(1+e t(x)t(y))\), so the density of \(S\) is
\(b+ec\). Hence \(I(C;S)=J_2\), and evenness
gives \(I(C;R)=J_2\). The two inverse branches of the map to
\((S,R)\) differ by the simultaneous half-shift, preserving this joint
density. The posterior bias is therefore determined by \((S,R)\),
so \(I(C;S,R)=K\). Unconditionally the density is \(m(x)m(y)\),
also invariant on both branches. The map is a degree-two
endomorphism preserving probability Haar, and its pushforward
density takes the common value on the two preimages. Thus
\(h(S,R)=2h(m)\), giving \(I(S;R)=2(A-B)\).
The chain rule now yields
\[
      2J_2=K+2(A-B)-I(S;R\mid C).
\]
Together with \(J_2\le K\) this gives
\[
                 D(p*p)\le\min\{B+\kappa(J), A+\kappa(J)/2\}.
\]

\begin{proof}[Proof of Theorem~\ref{main}]
First suppose \(p\) is constant on the cells of the dyadic grid of
level \(n\). The case \(n=0\) is Haar. Write \(m(x)=q(2x)\), where
\(q\) is even and constant on the grid of level \(n-1\).
The doubling map sends Haar to Haar and \(m*m(x)=q*q(2x)\), so
induction gives \(B\le F(A)\). The preceding estimate and
Lemma~\ref{bell} give \(D(p*p)\le F(D(p))\).
For arbitrary even finite-divergence \(p\), condition on successive
dyadic grids. The conditional densities are even and converge in
\(L^1\). Their divergences converge by Jensen and lower semicontinuity.
Their convolutions converge in \(L^1\) by contraction, and lower
semicontinuity gives the same inequality at the limit.

Proposition~\ref{arr} now transfers the assertion to \(G\).
Putting \(u=e^{-D(f)}\), we have
\(\log(2-u^2)\ge(1-u)\log2\) by concavity, and
\(\beta(f)^2\le1-(\int\sqrt f)^2\le1-u\) by Cauchy--Schwarz
and Jensen. This proves the jump bound. For sharpness on the circle,
wrap a centered normal of variance \(s^2\) modulo one and let
\(s\downarrow0\). Its variation distance from Haar tends to one.
The entropy lost on wrapping is at most the entropy of its nearest
integer, which tends to zero by the Gaussian tail bounds on the
individual cells. Apply this at variances \(s^2,2s^2\) to obtain the
limiting jump \((\log2)/2\).
\end{proof}

\section{All powers and the first mixing time}

Write \(r\) for the largest power of two at most \(n\) and
\(\theta=n/r-1\). Iteration of Theorem~\ref{main} and interpolation
give
\[
 D(f^{*n})\le-\tfrac12\left[(1-\theta)\log(1-\delta(f)^r)
                     +\theta\log(1-\delta(f)^{2r})\right].
\]
Indeed successive entropy increments equal the mutual information
between the first input and the ordered product, by conditioning and
Haar invariance. Adding an independent factor on the right can only
decrease this information. Thus the divergences lie below the chord
between successive dyadic times. These identities use only integrals
of densities and hold also on a nonmetrizable compact group by
\(L^1\) approximation of densities by continuous functions, or by
integration of the conditional log density ratios.

\begin{proof}[Proof of Theorem~\ref{time}]
At dyadic \(r\), \(\beta(f^{*r})^2\le1-e^{-D(f^{*r})}
\le\delta(f)^r\). Rounding the sufficient time up to a power of
two proves the upper bound. On the circle for \(C\ge1\) take the
uniform law on a centered arc of length \(e^{-C}\). Its first Fourier
coefficient is \(\lambda=\sin(\pi e^{-C})/(\pi e^{-C})\).
For \(0<C\le1\) take \(1+\sqrt C\cos(2\pi x)\), with divergence
at most \(C/2\) by \(\log u\le u-1\) and \(\lambda=\sqrt C/2\).
In both cases
\(-\log\lambda\ll-\log(1-e^{-2C})\), by the sine expansion at
large \(C\), the logarithmic asymptotic at zero and continuity on
the remaining compact ranges. At time \(n\) variation is at least
\(\lambda^n/2\) by testing a character. This proves the matching
lower estimate since \(\log(1/(2\epsilon))\ge\tfrac12\log(1/\epsilon)\).
\end{proof}

\section{The optimal order of one-step contraction}\label{contraction}

The preceding self-convolution bound also gives a two-input estimate.
For \(b\ge0\), let \(\gamma(b)\) be the largest constant such that
\[
           D(f*g)\le (1-\gamma(b))D(f)
\]
whenever \(D(g)=b\), uniformly over all compact connected groups.
Eve \cite[Section 4]{Eve} obtains the lower bound
\(e^{-2b}/(6000(1+b))\) for compact connected Lie groups,
observes that the argument applies to compact connected metrizable
groups, and gives the arc example used for the upper bound below.
The following argument removes the factor \(1+b\).

\begin{theorem}\label{contract}
For all \(b\ge0\),
\[
 \frac3{10} e^{-2b}\le\gamma(b)\le
  1-\left(\frac{\sin(\pi e^{-b})}{\pi e^{-b}}\right)^2 .
\]
In particular, for any ordered list of independent increments,
\[
 D(f*g_1*\cdots*g_k)\le
 D(f)\exp\left(-\tfrac3{10}\sum_{i=1}^k e^{-2D(g_i)}\right).
\]
\end{theorem}

\begin{proof}
Proposition~\ref{arr} reduces the first inequality to the circle with
both input entropies unchanged. On the circle put \(D_j=D(f*g^{*j})\)
with \(D_0=D(f)\). The drops \(D_j-D_{j+1}\) decrease. Indeed if
\(X\) has law \(f\), and \(Y_1,Y_2,\ldots,Y\) independently have
law \(g\) and are independent of \(X\), this drop is
\[
 I(Y\,;\,X+Y_1+\cdots+Y_j+Y).
\]
The next observation adds independent noise to this observation.
Data processing proves the claim. All entropies are finite by
contraction under averaging translations. In particular
\(D_0-D_1\ge (D_0-D_n)/n\).

We record the contraction estimate needed at time \(n\). A channel
with rows of pairwise total variation distance at most \(\rho\)
contracts relative entropy by the factor \(\rho\). Indeed, for laws
\(P,Q\) and a threshold \(t>0\), put
\[
 J_t(P,Q)=(P-tQ)_+(G)-(1-t)_+ .
\]
This is the smaller mass in the Jordan decomposition of \(P-tQ\).
Match this mass on both sides. The matched parts after the channel
differ by a signed measure of positive and negative masses at most
\(\rho J_t(P,Q)\), by convexity of variation. The unmatched mass has
just one sign and cannot increase the smaller mass beyond this bound.
Integrating in \(dt/t\) gives the assertion, since
\(D(P\Vert Q)=\int_0^\infty J_t(P,Q)\,dt/t\). For \(P\ll Q\)
the identity follows by integrating the scalar hinges for
\(u\log u-u+1\) at \(u=dP/dQ\), with the affine term subtracted
at one. This is the only case needed here.

Take the smallest dyadic integer \(n\ge e^{2b}\) and put
\(v=ne^{-2b}\in[1,2)\). By Theorem~\ref{main},
\[
 \delta(g^{*n})\le (1-e^{-2b})^n\le e^{-v}.
\]
The rows of convolution by this density are translates, of diameter
at most \(2\beta(g^{*n})\le\sqrt{2D(g^{*n})}
\le\sqrt{-\log(1-e^{-v})}\), by Pinsker's inequality.
Thus
\[
 \frac{D_0-D_1}{D_0}\ge e^{-2b}
     \frac{1-\sqrt{-\log(1-e^{-v})}}{v}
 \quad(D_0>0)
\]
since convolution preserves Haar. The function
\(v\mapsto\sqrt{-\log(1-e^{-v})}\) is convex, being the
\(\ell^2\) norm of the nonnegative convex coordinates
\(e^{-jv/2}/\sqrt j\) for \(j\ge1\). Its values at one and two are
less than \(7/10\) and \(2/5\), respectively. Indeed use
\(e>27/10\) and \(-\log(1-u)\le u+u^2/(2(1-u))\).
The chord is therefore below \(1-3v/10\).
This proves the lower bound. If \(D_0=0\) the conclusion is immediate.

For the other direction take \(g\) uniform on an arc of length
\(e^{-b}\) and \(f=1+t\cos(2\pi x)\). The amplitude after convolution
is multiplied in modulus by the displayed sinc factor. Taylor expansion
gives \(D(f)=t^2/4+O(t^4)\). Letting \(t\to0\) gives the upper bound.
The final estimate follows by iteration in the original group.
\end{proof}

\section{Long products of different increments}

We now fix a divergence budget for each factor. The sharp scale
for a long product comes from the largest possible modulus of
a single Fourier coefficient at each of these budgets.

For \(d>0\) put \(Z(t)=\int_\T e^{t\cos(2\pi x)}\,dx\),
\(r(t)=(\log Z)'(t)\), and let \(t_d>0\) solve
\(t_dr(t_d)-\log Z(t_d)=d\). Write \(R(d)=r(t_d)\). The left hand
side has derivative \(t r'(t)>0\) for \(t>0\), since \(r'\) is the
tilted variance. It tends to infinity by concentration of the tilted
measure on arbitrarily short arcs and binary data processing.

Fix \(0<a\le b<\infty\). For any continuous character \(\chi:G\to S^1\)
put \(\widehat f(\chi)=\int f\overline\chi\). A nontrivial character
has image the circle and takes Haar to Haar by connectedness.
For such a nontrivial \(\chi\) and \(d\in[a,b]\), choose
\(|w|=1\) maximizing
\(\int f\Re(w\chi)\), and let \(V=e^{t_d\Re(w\chi)}/Z(t_d)\).
Writing \(D(f\Vert V)=\int f\log(f/V)\), we obtain
\begin{equation}\label{tilt}
 t_d(R(d)-|\widehat f(\chi)|)=D(f\Vert V)+d-D(f).
\end{equation}

\begin{theorem}\label{hetero}
Suppose \(D(f_i)\le d_i\in[a,b]\), and set \(P=\prod_i R(d_i)\).
For some \(0<\omega<1\) depending only on \(a,b\), uniformly in
the compact connected group and the ordered factors,
\[
 D(f_1*\cdots*f_n)=
    \max_{\chi\ne1}\left|\prod_{i=1}^n\widehat f_i(\chi)\right|^2
                         +O_{a,b}(P^2\omega^n).
\]
An empty maximum is zero. The error is absolute on the scale
\(P^2\). When there is a nontrivial character the supremum of
the output divergence over \(D(f_i)\le d_i\) is
\(P^2(1+O_{a,b}(\omega^n))\). Along sequences with
\(n\to\infty\), the ratio to \(P^2\) tends to one precisely when,
eventually, a common nontrivial character can be chosen in each row
such that for its individually aligned tilts \(V_i\),
\[
                \sum_i [D(f_i\Vert V_i)+d_i-D(f_i)]\to0 .
\]
In this case \(\sum_i\|f_i-V_i\|_1^2\to0\).
\end{theorem}

\begin{lemma}\label{gap}
Right convolution by \(f\), \(D(f)\le d\in[a,b]\), has norm at most
\(R(d)\) on mean-zero \(L^2(G)\). Outside the constants and at most
one conjugate pair of characters its norm is at most \(\lambda R(d)\),
for some \(\lambda<1\) depending only on \(a,b\). The same holds on
the left.
\end{lemma}
\begin{proof}
For a real mean-zero unit vector \(v\), use the signed decreasing
rearrangement \(v^\#\), symmetric about zero, allowing negative
values. Proposition~\ref{arr} gives
\[
           \|v*f\|_2\le\|v^\#*f^\#\|_2\le R(d).
\]
For bounded \(v\) add a constant before applying convex square
comparison, then cancel the equal means. Truncation and recentering
pass to \(L^2\), since truncation commutes with quantiles. The last
inequality is Parseval and \eqref{tilt} on the circle. Real and
imaginary parts give the complex estimate.

Whenever \(\|v*f\|_2/R(d)\) tends to one, \(v^\#\) must tend in
\(L^2\) to \(\sqrt2\cos(2\pi x)\). Indeed the first coefficient
of \(f^\#\) dominates the absolute values of its other nonconstant
coefficients by layer cake on centered arcs and
\(|\sin(kx)|\le k\sin x\) for \(0\le x\le\pi\), \(k\ge1\).
Thus the first coefficient approaches \(R(d)\) in difference.
By \eqref{tilt} and Pinsker, \(f^\#\) approaches the centered tilt
in \(L^1\). These tilts have a uniform strict gap between the first
and all higher harmonics. For each fixed \(k\ge2\) the arc inequality
is strict at interior lengths, and the tilt has nonconstant levels.
Continuity in \(d\) and uniform Fourier decay by integration by parts
give the uniform assertion. Hence the nonconstant energy of \(v^\#\)
concentrates on the first pair. Evenness and decreasing order fix
the cosine and its positive sign.

Let \(T v=v*f\). The real spectral subspace of \(T^*T\) on mean-zero
functions above \(\lambda^2R(d)^2\) has dimension at most two for
\(\lambda<1\) sufficiently close to one. Otherwise, along a sequence
\(\lambda\uparrow1\), choose three real orthonormal vectors in this
subspace and collect their values as \(V(x)\in\R^3\). For each unit
\(w\), the rearrangement limit implies
\(\|(|w\cdot V|-\sqrt2)_+\|_2=o(1)\). A finite set of directions
with \(\max_w |w\cdot z|\ge0.95|z|\) yields
\(0.95\sqrt3\le\sqrt2+o(1)\), impossible.

This subspace is invariant under left translations, since these
commute with \(T\) and \(T^*\). The action is continuous by
approximation in \(L^2\) by continuous functions. A connected
group acts trivially in real dimension one and by rotations in
dimension two. There are no invariant mean-zero vectors by Haar
averaging. Thus any nonzero exceptional space is a rotation plane.
Complexification gives a conjugate pair of character lines, since
a translation eigenfunction divided by the corresponding character
is invariant. These lines and their orthogonal complements reduce
every convolution. Inversion proves the left version.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hetero}]
Mark each factor by its exceptional pair from Lemma~\ref{gap}
if present. Retain one most
frequent pair, or none if there are no marks. Each other character
has at least \(n/2\) factors with the \(\lambda\) improvement, and
the complement of all characters has that improvement at every step.
On the complement of the constants and the retained pair the suffix
after position \(j\) therefore has operator norm at most
\[
                     P R(a)^{-j}\lambda^{n/2-j}.
\]
This follows on the orthogonal sum of reducing spaces, with no
commutativity assumption on the remaining operators.

To justify the entropy expansion for unbounded densities choose
\(0<\tau<\min(\lambda R(a)/2,R(a)^2/2)\). Split each density into
its subdensities on \(f_i\le M\) and \(f_i>M\), where
\((b+1/e)/\log M\le\tau\). The tail mass \(q_i\le\tau\), and its
normalized divergence times \(q_i\) is at most \(b+2/e\), by
integrating \(f_i\log f_i\) on the tail and subtracting \(q_i\log q_i\).
Omit zero-mass terms. Terms with fewer than two bounded draws have
mass \(w\le(n+1)\tau^{n-1}\), and for \(n\ge2\) their weighted
normalized divergence is \(O_b((n+1)\tau^{n-2})\) by convexity and
contraction on one of the tails.

Group the other terms by their first two bounded positions \(i<j\),
leaving the suffix unsplit. After normalization each bounded draw
has \(L^2\) norm at most \(\sqrt{M/(1-\tau)}\). Write this term
after normalization as \(u*v*w\), where \(u\) is the prefix ending
just before \(j\), \(v\) is the bounded density at \(j\) and \(w\)
is the suffix, with an empty suffix acting as the identity.
Since \(u\) contains the bounded draw at \(i\), it has the same
\(L^2\) bound. Let \(\Pi\) project off the constants and the
retained pair. It commutes with convolution on both sides, so
\[
 \|\Pi(u*v*w)\|_\infty
 \le\|u\|_2\|(\Pi v)*w\|_2
 \le\frac{M}{1-\tau} P R(a)^{-j}\lambda^{n/2-j}.
\]
There are \(j-1\) choices of \(i\), each with weight at most
\(\tau^{j-2}\). The total uniform error outside the retained modes
is therefore bounded by
\[
 \frac M{1-\tau} P\lambda^{n/2}
      \sum_{j\ge2}(j-1)\tau^{j-2}(\lambda R(a))^{-j}
             =O_{a,b}(P\lambda^{n/2}).
\]
On normalizing the retained part its character coefficients differ
from the true coefficients by \(O(w)\). Hence it equals one plus the
retained conjugate pair with true coefficients, up to \(O(P\omega_0^n)\)
uniformly for some \(\omega_0<1\). The entropy Taylor expansion at one
gives the squared modulus of the coefficient up to \(O(P^2\omega_1^n)\)
for some \(\omega_1<1\), because the pair contributes twice its square
and \(P\le R(b)^n\). Restoring the discarded terms costs at most their
weighted divergence plus binary mixture entropy and the normalization
error, all exponentially small relative to \(P^2\) since
\(P\ge R(a)^n\). All unretained character products are at most
\(P\lambda^{n/2}\). Enlarge constants for bounded \(n\).

The maximum over characters is attained if positive. Indeed, for
any \(L^1\) density only finitely many character coefficients exceed
a given positive threshold in modulus, by bounded approximation
and Bessel's inequality. Aligned tilts prove sharpness. A product
of numbers in \([0,1]\)
tends to one precisely when the sum of their deficits tends to zero.
Use \eqref{tilt} and the uniform positive upper and lower bounds on
\(t_dR(d)\). Pinsker proves the final assertion.
\end{proof}

\begin{cor}
For \(n\) sufficiently large depending only on \(a,b\) one has
\(\tanh D(f_1*\cdots*f_n)\le\prod_i\tanh d_i\).
\end{cor}
\begin{proof}
It suffices by Theorem~\ref{hetero} to prove \(R(d)^2<\tanh d\).
Integration by parts gives \(r'(t)=1-r(t)^2-r(t)/t\). The inverse
function \(t(r)\) exceeds \(2r/(1-r^4)\). Near zero this follows from
\(t(r)=2r+r^3+O(r^5)\) by Taylor expansion of \(Z\). At any interior
equality the inverse slope would be \(2/(1-r^2)^2\), strictly above
\(2(1+3r^4)/(1-r^4)^2\), excluding a first crossing. Integrate in \(r\)
since the derivative of \(t(r)r-\log Z(t(r))\) is \(t(r)\), while
that of \(\operatorname{arctanh}(r^2)\) is \(2r/(1-r^4)\).
Compactness of \([a,b]\) makes the ratio uniformly below one.
\end{proof}
\section{Two different inputs}

We give two consequences at unequal input entropies.
Proposition~\ref{arcs} uses the full rearrangement comparison.
The next result needs only the distribution of one character.
Recall \(N(f)=e^{-2D(f)}\).

\begin{prop}\label{arcs}
If \(f,g\) are uniform densities on sets of Haar measures
\(0<a\le b\le1\), then
\[
 h(f*g)\ge\log b+\frac{a^2-(a+b-1)_+^2}{2ab}.
\]
Equality is attained by centered arcs on the circle. Moreover
\begin{equation}\label{hyper}
 N(f*g)\ge\frac{N(f)+N(g)}{1+N(f)N(g)}.
\end{equation}
Equivalently, \(\tanh D(f*g)\le\tanh D(f)\tanh D(g)\).
For arbitrary finite-divergence densities with support measures
summing to at most one, \(N(f*g)\ge N(f)+N(g)\).
\end{prop}
\begin{proof}
For the last assertion the centered rearrangements live on arcs whose
sum has length at most one. Lift to the real line and apply the ordinary
entropy power inequality. There is no overlap under reduction modulo
one except possibly at endpoints. Proposition~\ref{arr} proves the
claim on \(G\). This is also the range of the real comparison in
\cite{Satomi}.

For uniforms put \(c=(a+b-1)_+\). The overlap of the two arcs is \(a\)
on length \(b-a\), runs twice from \(a\) to \(c\) with unit absolute
slope, and when \(c>0\) equals \(c\) on length \(c\). Integrating
\(-s\log s\) with \(s\) the overlap divided by \(ab\) gives the formula.
To prove \eqref{hyper} only \(a+b>1,\ b<1\) remains. Set \(d=1-b\).
Using \(e^x\ge1+x\) at \(x=d(2a-d)/(ab)\), it suffices to check
\[
 P=b(2a-d)(1+a^2b^2)-a^3(1+b)(1+b^2)\ge0 .
\]
The derivative of \(P/a^3\) in \(a\) is
\(b(3d-4a+db^2a^2)/a^4\), whose numerator decreases on \([d,b]\).
Thus the minimum is at an endpoint. At \(a=d\) the required linear
comparison follows from \(a/b\ge(a/b)^2(1-b^4)/(1+a^2b^2)\).
At \(a=b\) the polynomial is
\(b(b-1)^2(2b^3+2b^2+b-1)\ge0\), since \(b\ge1/2\).
\end{proof}

\begin{prop}
Inequality \eqref{hyper} also holds whenever one input is
\(g=1+s\Re(w\chi)\), with \(0\le s\le1,\ |w|=1\) and a nontrivial
character \(\chi\). The other input may be any density of finite
divergence.
\end{prop}
\begin{proof}
By \eqref{tilt} and the inverse slope calculation above,
\(z=|\widehat f(\chi)|\) satisfies \(z^2\le\tanh D(f)\).
For \(D(f)=0\) this follows directly. Convolution changes the
amplitude \(s\) to \(sz\) and rotates the phase. Since the image
of the character is the full circle, the divergence at amplitude
\(s\) is \(C(s)=1-q+\log((1+q)/2)\), \(q=\sqrt{1-s^2}\).
Indeed expand the logarithm of
\(|1+w'e^{i\theta}|^2/(1+(w')^2)\) with \(w'=s/(1+q)\).
Only the constant and first harmonics survive integration against
\(1+s\cos\theta\). Continuity covers \(s=1\).

Now \(\tanh C(s)/s^2\) is increasing. Its derivative has the sign
of \(sC'(s)-\sinh(2C(s))\). With \(x=1-q=sC'(s)\) we have
\(C=x+\log(1-x/2)\) and
\[
 \frac{d(2C)}{dx}=\frac{2(1-x)}{2-x}
        \le\frac1{1+x^2}\le\frac1{\sqrt{1+x^2}},
\]
by \(x(1-2x+2x^2)\ge0\). Integrate to get
\(2C\le\operatorname{arsinh} x\). Thus
\(\tanh C(sz)\le z^2\tanh C(s)\), as required.
\end{proof}

\section{An exact correction on a finite cycle}

Let \(T,T'\) be iid in \(\Z/m\Z\), let \(d\) be a generator, and
write \(p_j=\Pr(T+T'=jd)\). Put \(V=\TV(T+T',T+T'+d)\).
Then
\[
 H(T+T')-H(T)\ge \tfrac12\log(2-e^{2H(T)}/m^2)-B(p),
 \qquad B(p)\le V/2.
\]
More precisely, with continuous endpoint conventions,
\[
 B(p)=\sum_j E(p_j,p_{j-1}),\qquad
 E(a,b)=\frac{a+b}{4}-\frac{ab}{2(a-b)}\log(a/b).
\]
To prove this, use \(d\) as coordinate and make each input uniform
inside its cell of width \(1/m\) on the circle. The resulting density
has entropy \(H(T)-\log m\). The fractional part of the sum of two
independent unit jitters is uniform. Given its value \(t\), the carry
is zero with probability \(t\) and one otherwise, by the triangular
density. The output entropy is therefore \(H(T+T')-\log m+B(p)\),
where integrating the entropy gain from interpolating two adjacent
masses gives the displayed \(E\). Apply Theorem~\ref{main}.
For \(a+b>0\), set \(x=(a-b)/(a+b)\). Direct expansion gives
\[
 E(a,b)=\frac{a+b}{4}\sum_{n\ge1}
                \frac{2x^{2n}}{(2n-1)(2n+1)} .
\]
The coefficients sum to one and the first is \(2/3\), whence
\((a-b)^2/(6(a+b))\le E(a,b)\le |a-b|/4\). This proves the
variation estimate, including at zero masses.

\section{The profile near Haar measure}

We now allow \(G\) to be any compact Hausdorff group, possibly
disconnected. We keep the preceding conventions for Haar probability,
\(D\), \(\delta\) and convolution. Write
\[
 M_G(a,b)=\sup_{D(f)=a,\,D(g)=b}D(f*g).
\]
On connected groups the rearrangement theorem implies
\(M_G(a,b)\le M_{\T}(a,b)\) whenever the levels are attainable.
If \(G\) is connected and admits a nontrivial character, its image
is the full circle. Pulling back both circle densities along
that character preserves convolution and relative entropy, so in
this case the profiles agree at every level. Finite images prevent
this argument in the disconnected case. Four moments of a
character determine the first correction. The fifth moment
distinguishes a character of order five from one of higher order.
Here and below quotients and characters are continuous.
A nontrivial group admits densities at every
sufficiently small divergence, by varying a bounded nonconstant
perturbation of one.

Eve \cite[Section 2]{Eve} proved that for nontrivial compact Lie groups
the leading term of \(M_G(a,b)\) is \(2ab/d_{\R}(G)\), where
\(d_{\R}(G)\) is the smallest dimension of a nontrivial irreducible
real orthogonal representation. In particular a rotation plane gives
coefficient one in the absence of a real sign character. The same
work \cite[Section 7]{Eve} gives a two-mode example on the circle
separating the heat kernel from the optimum. The sign of the
correction to the optimal value decides a nonlinear inequality
when the leading coefficient is one. Write \(\sigma_G=1\) if
\(G\) has a quotient of order five, and \(\sigma_G=0\) otherwise.
Set
\[
 F_G(a,b)=ab\left(1-\frac{a+b}{4}
          +\sigma_G\frac{a^{3/2}+b^{3/2}}{60}\right).
\]

\begin{theorem}\label{profile}
Suppose \(G\) has no quotient of order two or three. There are
absolute constants \(C,\epsilon>0\) such that, if \(0<a,b\le\epsilon\),
then for every pair with these divergences
\begin{equation}\label{upper}
 D(f*g)\le F_G(a,b)+Cab(a+b)^2 .
\end{equation}
If \(G\) admits a nontrivial character, then
\[
 M_G(a,b)=F_G(a,b)+O\big(ab(a+b)^2\big)
\]
with absolute error constant. In particular this holds on the
circle and on every nontrivial compact connected abelian group,
where \(\sigma_G=0\).
\end{theorem}

For example, the profiles on the group of order five and on the
circle satisfy
\[
 M_{\Z/5\Z}(a,a)-M_{\T}(a,a)=a^{7/2}/30+O(a^4).
\]
The two groups have the same leading coefficient and the same
cubic correction.

\begin{cor}\label{fifth}
Suppose that each group in a sequence has a quotient of order
five and none of order two or three. Let \(D(f)=a>0\),
\(D(g)=b>0\) and \(h=a+b\to0\). If
\[
                M_G(a,b)-D(f*g)=o(ab h^{3/2}),
\]
then eventually there is a character \(\chi\) of order five
and two densities \(V,V'\) proportional respectively to
\(e^{t\Re(w\chi)}\) and \(e^{t'\Re(w'\chi)}\) such that
\[
 \frac{D(f\Vert V)}a+\frac{D(g\Vert V')}b=o(h^{3/2}),
 \qquad t\sim2\sqrt a,\quad t'\sim2\sqrt b .
\]
The phases \(w,w'\) have modulus one. If \(a/b\) stays bounded
above and away from zero then \(w^5,(w')^5\to1\).
\end{cor}

\begin{cor}\label{local}
A compact group admits the inequality
\[
               \tanh D(f*g)\le\tanh D(f)\tanh D(g)
\]
for all pairs with \(D(f),D(g)\le\epsilon_G\), for some
\(\epsilon_G>0\), if and only if it has no quotient of order
two or three. In that case the radius may be chosen absolutely,
and in a sufficiently small absolute neighborhood the margin is
at least \(ab(a+b)/8\).
\end{cor}

There is a second classification under a pointwise upper bound
on the densities. We return to \(\delta(f)=1-e^{-2D(f)}\).

\begin{theorem}\label{cap}
For a compact group \(G\) the following are equivalent.
\begin{enumerate}
\item There is no quotient of order two.
\item Whenever \(0\le f,g\le2\) are probability densities,
\(\delta(f*g)\le\delta(f)\delta(g)\).
\end{enumerate}
In this case
\[
 \delta(f)\delta(g)-\delta(f*g)\ge
 \frac1{2500}\|f-1\|_2^2\|g-1\|_2^2 .
\]
In particular \(\delta(f_1*\cdots*f_n)\le\prod_j\delta(f_j)\)
for densities bounded by two, in any prescribed order.
\end{theorem}

For independent variables, the first inequality in
Corollary~\ref{local} says that their entropy powers
\(u=e^{-2D(f)},v=e^{-2D(g)}\) produce an output power at least
\((u+v)/(1+uv)\). The second comparison gives \(u+v-uv\).
The former is stronger since its excess is
\(uv(1-u)(1-v)/(1+uv)\). For related entropy growth on compact
abelian groups see \cite{GKSW}. The small-divergence condition
allows peaks of arbitrary height. Conversely the upper bound two
allows divergences up to \(\log 2\). The proofs use different
information about the inputs.

\section{Convolution on real invariant subspaces}

For real mean-zero \(u,v\) in \(L^2(G)\), if every nontrivial real
orthogonal representation has dimension at least \(d\), then
\begin{equation}\label{real}
                  \|u*v\|_2^2\le d^{-1}\|u\|_2^2\|v\|_2^2 .
\end{equation}
We recall the multiplicity proof used in \cite[Section 2]{Eve}.
The operator \(T_u v=u*v\) commutes with right translations and has
kernel \(u(xy^{-1})\), hence squared Hilbert--Schmidt norm
\(\|u\|_2^2\). If nonzero, \(T_u^*T_u\) has a finite-dimensional
top eigenspace orthogonal to constants. It is right invariant and
contains no fixed vectors, by averaging translations. Translations
are strongly continuous by approximation by continuous functions,
so the eigenvalue has multiplicity at least \(d\). Taking the
trace proves \eqref{real}. These arguments on a nonmetrizable group
can use \(L^2\) limits of continuous functions for the kernels,
by invariance of Haar measure.

Suppose there is no quotient of order two. Then \(d=2\) is
admissible. Group the nontrivial characters into conjugate pairs
\(p\), and let \(A_p,B_p\) be the energies (squared projection
norms) of \(u,v\) on their real planes. Denote by \(A_*,B_*\)
the remaining energies. Then
\begin{equation}\label{split}
 \|u*v\|_2^2\le\tfrac12\sum_p A_p B_p+\tfrac13 A_*B_* .
\end{equation}
Indeed, \(\widehat u(\chi)=\int u\overline\chi\) multiplies under
convolution, and \(A_p=2|\widehat u(\chi)|^2\). Convolving a
character with an orthogonal remainder in either order gives zero.
The remaining subspace has no invariant real plane. Otherwise the
determinant character on this plane is trivial by hypothesis, so
the action is by rotations and splits over the complex numbers
into characters. An eigenfunction of all right translations with
eigencharacter \(\chi\) is a multiple of \(\chi\), since multiplying
it by \(\bar\chi\) gives a fixed vector. This is impossible in
the remainder. The trace argument there gives the factor \(1/3\).
Only countably many projections of a given vector can be nonzero.

\section{The profile for bounded inputs}

In this section assume there are no quotients of orders two and
three. Fix an absolute density bound \(M>2\). All constants in this
section may depend on \(M\). We first show that if the leading
coefficient approaches one, the same character pair must account for
almost the entire output. We will then quantify the cost of the
remaining input modes.

\begin{lemma}\label{select}
Along any sequence of groups and densities \(f,g\le M\) with
\(a,b>0\), \(a+b\to0\) and \(D(f*g)/(ab)\ge 1-o(1)\), there are
eventually characters \(\chi\ne1\) such that
\[
     |\widehat f(\chi)|^2/a\to1,\qquad
     |\widehat g(\chi)|^2/b\to1.
\]
\end{lemma}
\begin{proof}
Put \(x=f-1,y=g-1\) and \(h=a+b\). Since the second derivative of
\(t\log t-t+1\) on \((0,M]\) is at least \(1/M\),
\(\|x\|_2^2\le2Ma\), \(\|y\|_2^2\le2Mb\). Thus
\(\|x*y\|_\infty\le 2M\sqrt{ab}\) and
\[
 D(f*g)=(1/2+O_M(h))\|x*y\|_2^2 .
\]
As in the bounded-input argument of \cite[Section 2]{Eve}, let \(x_0\) be
\(x\ind_{\{|x|\le h^{1/4}\}}\) minus its mean, and define \(y_0\)
in the same way. Local Taylor bounds and centering give
\(\|x_0\|_2^2\le 2(1+h^{1/4})a\). Also
\(\|x-x_0\|_1\le 4Ma/h^{1/4}=o(\sqrt a)\).
The corresponding bounds hold for \(y\). By Young's inequality,
\(\|x*y-x_0*y_0\|_2=o(\sqrt{ab})\).

Apply \eqref{split} to \(x_0,y_0\). Normalize each energy list
by its total to obtain probability vectors \(\alpha,\beta\).
The totals must be \((2+o(1))a,(2+o(1))b\), since otherwise
\eqref{real} with \(d=2\) would contradict the hypothesis.
Moreover
\[
       1-o(1)\le\sum_p\alpha_p\beta_p+
                           \tfrac23\alpha_*\beta_*\le1 .
\]
The right side before the last inequality is a weighted average
of the \(\alpha_p\) and \(2\alpha_*/3\). A character coordinate
therefore has \(\alpha_p=1-o(1)\), and the sum of all other
contributions is \(o(1)\), giving \(\beta_p=1-o(1)\).
The \(L^1\) bounds transfer both coefficients to the original inputs.
\end{proof}

\subsection{The entropy cost of one coefficient}
For a nontrivial character \(\chi\) the powers \(\chi^j\),
\(1\le j\le4\), are nontrivial under our assumptions. Indeed
an image of order four would also give a quotient of order two.
For a phase \(|w|=1\) set
\[
 C=\Re(w\chi),\qquad
 \xi=\ind_{\{\chi^5=1\}}\Re(w^5).
\]
The first four moments of \(C\) are \(0,1/2,0,3/8\).
In \(2^5 C^5=(w\chi+\overline{w\chi})^5\) only the two extreme
powers can have nonzero integral, so \(\int C^5=\xi/16\).
Consequently, uniformly in the character and phase,
\begin{align*}
 L(t)=\log\int e^{tC}
    &=t^2/4-t^4/64+\xi t^5/1920+O(t^6),\\
 L'(t)&=t/2-t^3/16+\xi t^4/384+O(t^5).
\end{align*}
The errors are uniform since \(|C|\le1\). Choose the phase with
\(z=\int f C=|\widehat f(\chi)|\). For small \(z\ge0\), solve
\(L'(t)=z\). This is possible uniformly since \(L''(0)=1/2\)
and the third derivatives are uniformly bounded near zero. Then
\(t=2z+z^3-\xi z^4/12+O(z^5)\). Integrating this inverse
function from zero to \(z\) gives \(tz-L(t)\).
With \(V=e^{tC-L(t)}\) we obtain
\begin{equation}\label{cost}
 a= D(f\Vert V)+tz-L(t)
   =D(f\Vert V)+z^2+z^4/4-\xi z^5/60+O(z^6).
\end{equation}
The single-character bound in \cite[Appendix B]{Geometry}
uses the corresponding exponential tilt for a circle-valued
character with uniform image. Here the phase enters the entropy
cost for the first time at degree five.

Write \(A=D(f\Vert V)\). If \(X\) is the projection of \(x=f-1\)
onto the character pair and \(u=x-X\), then
\begin{equation}\label{rem}
                  \|u\|_2^2=O_M(A+a^2).
\end{equation}
Indeed \(\|f-V\|_2^2\le 2M A\) by the same second derivative
bound, since \(V\le M\) for small \(t\), and the linear terms in
the pointwise Bregman formula give the stated relative entropy.
The distance from \(V-1\) to the plane is \(O(t^2)=O(a)\)
by expansion. For \(g\) use the same character, its own phase,
and write \(z',\xi',B,Y,v\) for the corresponding quantities.

\begin{lemma}\label{bounded-profile}
For \(f,g\le M\) and sufficiently small \(h=a+b\), the upper
bound \eqref{upper} holds with a constant depending only on \(M\).
If \(a,b>0\) and \(D(f*g)\ge ab(1-h/4)\), there is a nontrivial
character for which the preceding tilts satisfy
\begin{equation}\label{slack}
\begin{split}
 \frac{F_G(a,b)-D(f*g)}{ab}
 &\ge \frac12\left(\frac Aa+\frac Bb\right)-C_M h^2\\
 &\quad+\frac{(\sigma_G-\xi)a^{3/2}+(\sigma_G-\xi')b^{3/2}}{60}.
\end{split}
\end{equation}
\end{lemma}
\begin{proof}
If \(D(f*g)<ab(1-h/4)\) the upper bound is immediate.
If \(ab=0\) the output is Haar. In the remaining range choose a
character maximizing the smaller of the two ratios in
Lemma~\ref{select}. Along every sequence with \(h\to0\) that
lemma supplies a pair for which both ratios tend to one.
The maximum exists for small \(h\) by square summability, and
neither ratio can exceed \(1+o(1)\) by \eqref{cost} and
Pinsker's inequality. Put \(\alpha=A/a,\ \beta=B/b\).
Then \(\alpha+\beta=o(1)\) by \eqref{cost}. Inverting that formula
gives
\[
 \frac{z^2}{a}=1-\alpha-\frac a4(1-\alpha)^2
        +\frac{\xi a^{3/2}}{60}(1-\alpha)^{5/2}+O(a^2)
\]
and similarly for \(z'\).
Decompose \(x*y=Z+w\) with \(Z=X*Y\) and \(w=u*v\).
The two terms are orthogonal,
\(\int Z^2=2z^2(z')^2\), and \(\int Z^3=0\) because the
first and third character powers are nontrivial. By \eqref{rem},
\[
 \|w\|_2^2\ll_M ab(\alpha+a)(\beta+b),\qquad
 \|Z\|_\infty+\|w\|_\infty\ll_M\sqrt{ab}.
\]
Thus \(\left|\int (Z+w)^3\right|\ll_M ab\|w\|_2\) by factoring
the difference of the cubes. The fourth-order remainder in the
integrated entropy expansion is \(O_M(a^2b^2)\). With
\(s=\alpha+\beta\) we obtain
\begin{align*}
 \frac{D(f*g)}{ab}
 &\le \frac{z^2(z')^2}{ab}
 +O_M\big((s+h)^2+h(s+h)+h^2\big)\\
 &\le 1-\frac h4-s+
       \frac{\xi a^{3/2}+\xi' b^{3/2}}{60}
       +O_M(s^2+hs+h^2).
\end{align*}
For small \(h\) the terms containing \(s\) in the error are at
most \(s/2\), uniformly. Indeed a sequence where this absorption
fails would contradict \(s=o(1)\) for the selected pairs.
This gives \eqref{slack}.
Both \(\xi,\xi'\le\sigma_G\), since a nontrivial character
whose fifth power is trivial maps onto a cyclic group of order
five. This proves \eqref{upper} with a constant depending only
on \(M\).
\end{proof}

\section{Arbitrary inputs and sharpness}

\begin{proof}[Proof of Theorem~\ref{profile}]
Set \(K=e^4\), \(m=\int\min(f,K)\), \(p=1-m\), and
\(f_0=\min(f,K)/m\). Define \(n,q,g_0\) in the same way.
As in the clipping argument of \cite[Section 2]{Eve}, convexity gives
\begin{equation}\label{clip}
 ma_0\le a-4p,\qquad nb_0\le b-4q,\qquad
 D(f*g)\le mnD(f_0*g_0)+pb+mq a_0 ,
\end{equation}
where \(a_0=D(f_0), b_0=D(g_0)\). Indeed clipping loses at least
\(p\log K\) in the integral of \(t\log t-t+1\), and normalization
subtracts the nonnegative \(m\log m-m+1\) from this integral
to give \(ma_0\). For the convolution, split off the excess of
\(f\) first, using \(D(u*g)\le b\) for any density \(u\) by
convexity and translation invariance. Then split off the excess of
\(g\) in \(f_0*g\). Zero-weight components can be omitted.

Here \(a_0\le a,b_0\le b\) for \(a,b<1\), and the clipped densities
are bounded by \(M=2K\). Put \(h=a+b\).
Since \(x\mapsto -x/4+\sigma_G x^{3/2}/60\) is decreasing on
\([0,1]\), Lemma~\ref{bounded-profile} gives
\[
 mnD(f_0*g_0)\le mn F_G(a_0,b_0)+O(ab h^2)
                  \le F_G(ma_0,nb_0)+O(ab h^2).
\]
This includes zero divergences by Haar absorption.
On the small rectangle \([0,a]\times[0,b]\) the partial derivatives
of \(F_G(x,y)\) are at least \(y/2,x/2\), respectively.
Decrease the first argument and then the second. It follows that
\[
 F_G(a,b)-F_G(ma_0,nb_0)
 \ge (a-ma_0)b/2+(b-nb_0)ma_0/2
 \ge 2pb+2qma_0.
\]
Thus the exact entropy cost of the clipped mass absorbs both
exceptional terms of \eqref{clip}, even if \(b/a\) tends to zero
or infinity. This proves the upper bound.

For the lower bound take a character of order five if one exists,
and otherwise any nontrivial character. Choose \(f,g\) to be the
two exponential tilts in this character with phase one and with
divergences \(a,b\).
The divergence \(tL'(t)-L(t)\) increases strictly for small \(t>0\)
and reaches a fixed positive level uniformly by the variance bound.
The first coefficient is real by inversion symmetry and positive
for small positive \(t\). Hence \(A=B=0\) in \eqref{cost}
and \(\xi=\xi'=\sigma_G\).
The two-sided Taylor estimates in the bounded argument give
\[
  D(f*g)= z^2(z')^2+O(ab h^2)
        =F_G(a,b)+O(ab h^2).
\]
Existence of a nontrivial character on a nontrivial compact abelian
group follows from character separation.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{fifth}]
Use the clipping notation of the preceding proof. Its derivative
comparison, before estimating \(a-ma_0\) and \(b-nb_0\) by the
discarded masses, gives
\begin{align*}
 F_G(a,b)-D(f*g)
 &\ge mn\big(F_G(a_0,b_0)-D(f_0*g_0)\big)\\
 &\quad+\tfrac14(a-ma_0)b+\tfrac14(b-nb_0)ma_0 .
\end{align*}
Indeed \(p\le(a-ma_0)/4\) and \(q\le(b-nb_0)/4\) in
\eqref{clip}. The left side is \(o(ab h^{3/2})\) by
Theorem~\ref{profile}, and the first term on the right is bounded
below by \(-O(ab h^2)\). Thus \(ma_0/a=1-o(h^{3/2})\) and then
\(nb_0/b=1-o(h^{3/2})\). In particular \(a_0\sim a,\ b_0\sim b\),
and the clipped pair has deficit \(o(a_0b_0 h^{3/2})\) from
\(F_G(a_0,b_0)\).

Since \(\sigma_G=1\), the correction
\((a_0^{3/2}+b_0^{3/2})/60\) is bounded below by a positive
constant times \(h^{3/2}\). The clipped pair is therefore in
the range of \eqref{slack}. With \(V,V'\) its fitted tilts,
that inequality gives
\[
 \frac{D(f_0\Vert V)}{a_0}+\frac{D(g_0\Vert V')}{b_0}
 +(1-\xi)a_0^{3/2}+(1-\xi')b_0^{3/2}=o(h^{3/2}).
\]
At least one phase coefficient tends to one along any subsequence
on which the same input is larger. Thus the selected common
character has order five eventually, and for comparable inputs
both phase coefficients tend to one. The expansion
\eqref{cost} gives the scales in the statement.
Finally \(\|f-f_0\|_1\le2p\), so
\[
 D(f\Vert V)-D(f_0\Vert V)
 \le a-a_0+2tp=o(a h^{3/2}).
\]
Use the same argument for the second input.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{local}]
Since \(\tanh a\tanh b=ab(1+O(h^2))\) and
\(\tanh D(f*g)\le D(f*g)\), the theorem gives the asserted
margin after decreasing the radius. A zero input divergence gives
equality. Conversely on the two-element quotient use \(f=g=1+t\chi\)
for its sign character. The divergence is \(t^2/2+O(t^4)\) and
the convolution replaces \(t\) by \(t^2\), so the output has twice
the proposed leading coefficient. On the three-element quotient use
the density \((1+2t,1-t,1-t)\) relative to uniform probability.
Convolution again squares \(t\), while the divergence is
\(t^2-t^3/3+O(t^4)\). The output hyperbolic tangent exceeds the
product by \(2t^5/3+O(t^6)\) as \(t\downarrow0\).
Pullback by the quotient map preserves the integrals and convolution.
\end{proof}

\section{Densities bounded by two}

Put \(\varphi(s)=(1+s)\log(1+s)-s\). For \(0\le t\le1\) put
\[
 L_0(t)=\frac{(1-t)\log(1-t)+2t\log2}{1+t},\qquad
 U_0(t)=\frac{\varphi(-t)+2\varphi(t/2)}{3}.
\]
Suppose \(G\) has no quotient of order two and \(f,g\le2\).
Use \(A=\|f-1\|_2^2,\ B=\|g-1\|_2^2,\ m=\sqrt{AB}\), all in
\([0,1]\). We claim
\begin{equation}\label{hermite}
 D(f)\ge L_0(A),\qquad D(g)\ge L_0(B),\qquad
 D(f*g)\le U_0(m).
\end{equation}
Interpolate \(t\log t\) by a quadratic tangent at \(1-A\) and
matching the value at two. For \(0<A<1\) this is a minorant on
\([0,2]\), since the Hermite remainder has the sign of
\(-(t-1+A)^2(t-2)\) by the negative third derivative.
Continuity handles zero. A variable taking values \(1-A,2\)
with probabilities \(1/(1+A),A/(1+A)\) matches the first two
moments of \(f\) and attains equality. At \(A=0,1\) the moments
already determine the law of \(f\). The same proof applies to \(g\).

For the output put \(Z=f*g-1=(f-1)*(g-1)\). We have
\(\int Z=0,\ |Z|\le m,\ \int Z^2\le m^2/2\), by Cauchy--Schwarz
and \eqref{real}. Now interpolate \(\varphi\) at \(-m,m/2\)
with tangency at \(m/2\). The remainder has the sign of
\(-(s+m)(s-m/2)^2\), giving a majorant. Its quadratic coefficient
is nonnegative by convexity, so its expectation is greatest at
variance \(m^2/2\). The two contact points with probabilities
\(1/3,2/3\) realize the required moments and give \(U_0(m)\).
The case \(m=0\) is immediate and \(m=1\) follows by scaling
\(Z\) by a factor tending to one from below.

\begin{lemma}\label{scalar}
For \(0\le t\le1\) put \(H(t)=(7279+183t^{20})/10000\) and
\(\eta=14/100000\). Then
\[
 1-e^{-2L_0(t)}\ge t(H(t)+\eta),\qquad
 1-e^{-2U_0(t)}\le t^2(H(t)-\eta)^2.
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{cap} assuming Lemma~\ref{scalar}]
Write \(H(t)=c+dt^{20}\). The identity
\[
          H(A)H(B)-H(m)^2=cd(A^{10}-B^{10})^2
\]
allows us to multiply the two input comparisons without a loss.
Indeed, by \eqref{hermite} and the lemma the margin is at least
\[
 AB\big((H(A)+\eta)(H(B)+\eta)-(H(m)-\eta)^2\big)
 \ge 4c\eta AB\ge AB/2500.
\]
Convolution with any density preserves the upper bound two, giving
the asserted iteration. If an order-two quotient exists, the density
twice the indicator of its kernel is idempotent and has
\(\delta=3/4\). It violates the inequality.
\end{proof}

\subsection{An exact scalar certificate}

\begin{proof}[Proof of Lemma~\ref{scalar}]
Set \(q=H+\eta,\ r=H-\eta,\ p=tq,\ v=t^2r^2\) and
\(S_n(z)=\sum_{j=0}^{n-1} z^j/(j+1)\). The endpoint \(t=0\)
is immediate. For \(t>0\), taking logarithms reduces the claims to
\[
 \frac{2(1+t)L_0(t)}t\ge (1+t)q\frac{-\log(1-p)}p,\qquad
 \frac{2U_0(t)}{t^2}\le r^2\frac{-\log(1-v)}v .
\]
Put \(N=128\), \(b_0=2\sum_{j=0}^6 3^{-2j-1}/(2j+1)<\log 2\).
The series of \((1-t)\log(1-t)\) bounds the first left side below by
\[
 A_1=2\left(2b_0-1+\sum_{j=1}^N\frac{t^j}{j(j+1)}\right).
\]
Since \(p\le3/4\), the first right side is at most
\(B_1=(1+t)q(S_{32}(p)+4p^{32}/33)\).
With \(w_j=1+(-1)^j2^{-j-1}\), the second left side is
\(\frac23\sum_{j\ge0} w_j t^j/((j+1)(j+2))\) and is at most
\[
 B_2=\frac23\left(\sum_{j=0}^{N-1}\frac{w_j t^j}{(j+1)(j+2)}
                +\frac{(1+2^{-N-1})t^N}{N+1}\right).
\]
This follows by summing the telescoping tail, including at \(t=1\).
The second right side is at least \(A_2=r^2 S_{16}(v)\).

For clarity we give exact arithmetic details of the two remaining
polynomial signs. For \(P=A_i-B_i=\sum_{j=0}^d P_jt^j\), the
coefficient of \(y^k\) in \((1+y)^d P(1/(1+y))\) is
\[
              c_k=\sum_{j=0}^{d-k}\binom{d-j}{k}P_j .
\]
For \(i=1,2\) the degrees are \(693,670\) and the floors of
\(10^6\min_k c_k\) are respectively \(13562,2359\).
Here is a reproducible recurrence using rational arithmetic only.
Form the coefficient lists of \(A_1,B_2\) from the displays above.
For \(j=0,\ldots,32\) subtract from the list of \(A_1\) at indices
\(j+20i,j+20i+1\), \(0\le i\le j+1\), the quantity
\[
 \frac{1+3\ind_{\{j=32\}}}{j+1}\binom{j+1}{i}
 (72804/10^5)^{j+1-i}(183/10^4)^i.
\]
Starting from the negative of the list of \(B_2\), for
\(0\le j<16,\ 0\le i\le2j+2\), add at index \(2j+20i\)
\[
 \frac1{j+1}\binom{2j+2}{i}
 (72776/10^5)^{2j+2-i}(183/10^4)^i .
\]
Missing entries start at zero. For each resulting list initialize
\(c_0,\ldots,c_d\) to zero. For each \(j\) start \(u=P_j\) and
for \(k=0,\ldots,d-j\) in increasing order add \(u\) to \(c_k\),
then replace \(u\) by \(u(d-j-k)/(k+1)\).
This gives the stated integers by the binomial formula and proves
both signs on substituting \(y=(1-t)/t\).
\end{proof}

\section{Larger upper bounds and a limitation}

Suppose \eqref{real} holds with dimension parameter \(d\).
For \(M>1\) put \(c_M=(M\log M-M+1)/(M-1)^2\).
If \(f,g\le M\) and \(d c_M\ge2M\), then the product
inequality for \(\delta\) holds. In particular any
\(M=c\sqrt{d\log d}\) with fixed \(0<c<1/2\) suffices for
large \(d\).
Indeed \(A,B\le M-1\), and
\[
 \frac{s\log s-s+1}{(s-1)^2}
    =\int_0^1\frac{1-u}{1+u(s-1)}\,du
\]
is decreasing. Thus \(D(f)\ge c_M A\). By concavity of
\(1-e^{-2t}\), \(\delta(f)\ge A/M\), using
\((M+1)\log M\ge2(M-1)\) at the endpoint \(A=M-1\).
The latter follows by differentiating
\(\log M-2(M-1)/(M+1)\). The same bounds hold for \(g\).
Jensen under the output law gives \(D(f*g)\le\log(1+AB/d)\).
Assume \(A\le B\), as the bounds are symmetric. If \(c_M A\le\log2\)
then \(\delta(f)\ge c_M A\) by the chord on this interval, so
\(\delta(f)\delta(g)\ge c_M AB/M\ge2AB/d\ge\delta(f*g)\).
Otherwise
\(\log2+2\log(1+AB/d)\le\log2+2AM/d\le2c_M A\),
so \(1-\delta(f)\delta(g)\le2e^{-2c_M A}\le(1+AB/d)^{-2}\).
Finally \(d c_M/(2M)\to1/(4c^2)\) at the indicated scale.

Without additional group hypotheses the bound two in
Theorem~\ref{cap} cannot be raised to \(2.42\).
On the three-element group take \(f_t=(1+2t,1-t,1-t)\)
relative to Haar probability, with \(t=71/100\). Then
\(f_t*f_t=f_{t^2}\) and \(\|f_t\|_\infty=2.42\).
Write \(n(t)=e^{-2D(f_t)}\). We have
\(n(t)>38783/100000\), \(n(t^2)<62519/100000\), while
\(2(38783/100000)-(38783/100000)^2>62519/100000\).
These comparisons can be checked by integer powers using
\[
 n(u/v)^{3v}=\frac{v^{6v}}
 {(v+2u)^{2(v+2u)}(v-u)^{4(v-u)}} .
\]
Thus \(n(t^2)<2n(t)-n(t)^2\). The optimal upper bound common
to all groups with no order-two quotient remains undetermined.

\begingroup\raggedright

\endgroup
\end{document}